\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{enumitem}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\indep}{\mathrel{\perp\!\!\!\perp}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ch}{ch}
\newcommand{\spec}{\mathcal Q}

\hypersetup{
  pdfauthor={Junho Yeo},
  pdftitle={A Perfect-Power Criterion for Entropy-Optimal Secret Sharing on Forests},
  pdfsubject={Preprint, version 1.1},
  pdfkeywords={entropy, graph access structures, secret sharing, stability, support size}
}
\begin{document}

\title[Entropy-optimal secret sharing on forests]{A Perfect-Power Criterion for\\ Entropy-Optimal Secret Sharing on Forests}

\author{Junho Yeo}
\address{Independent Researcher}
\email{i@junho.io}
\urladdr{https://orcid.org/0009-0005-7827-6941}

\date{December 22, 2026 (v1.1)}


\begin{abstract}
For perfect secret sharing on forests, we prove that the same arithmetic
condition governs exact attainment and arbitrarily close approximation
of the optimal entropy ratio.
A core is a connected vertex set in which every vertex has a neighbor
outside the set. For a finite forest with at least one edge and maximum
core size $c$, the minimum ratio of the largest share entropy to the
secret entropy is known to be $2-1/c$. We prove that this minimum is
attainable with exactly $q$ possible secrets if and only if $q=t^c$
for some integer $t\geq 2$. For every other fixed $q\geq 2$, we give
an explicit positive lower bound on the gap above the optimum,
independent of the share alphabet sizes. We assume neither linearity
nor uniformity. Equality in the lower bound on the sum of share
entropies over a core forces
the secret and each core share to be uniform on their respective
supports, even when the share entropies differ. For fixed admissible
$q$, we prove a sharp stability bound in total variation: near the
optimum, each share on a maximum core is nearly uniform on a suitable
subset of its support. For independent
fair bits, the optimal ratio is attainable precisely at block lengths
divisible by~$c$.
\end{abstract}

\maketitle

\section{Which secret sizes attain the optimum?}

On a four-vertex path the sum of the two middle share entropies is
at least three times the secret entropy. A scheme attaining the optimal
maximum ratio $3/2$ makes both middle entropies equal to $3H(S)/2$.
Must the number of possible secrets be a square? If the secret and
both middle shares are uniform, the answer follows by taking logarithms
of their support sizes. With an entropy objective, however, none of
these distributions is required to be uniform. We prove that equality
itself forces the missing uniformity and determine the resulting
support sizes for every finite forest.

\subsection{The model}
Let $G$ be a finite simple graph with at least one edge. A perfect
scheme consists of finite random variables $S$ and $(X_v)_{v\in V(G)}$,
with $H(S)>0$, satisfying
\[
 H(S\mid X_u,X_v)=0\quad(uv\in E(G)),\qquad
 I(S;X_A)=0\quad(A\text{ independent in }G).
\]
Here $X_A$ denotes the tuple of shares in $A$. All logarithms are to
base two unless specified otherwise. The support consists of symbols of positive
probability; unused symbols never count. We allow arbitrary joint laws.
Write
\[
 \rho=\frac{\max_v H(X_v)}{H(S)},\qquad
 \sigma(G)=\inf\rho,\qquad
 \spec(G)=\{|\supp S|:\rho=\sigma(G)\},
\]
where the infimum and the set range over perfect schemes on $G$.
We call $\spec(G)$ the \emph{support spectrum}. Attainment concerns
the entropy ratio of one finite scheme, with no limiting operation.

For a forest let a \emph{core} be a nonempty connected vertex set $C$
such that every $v\in C$ has a neighbor outside $C$. Let $c=c(G)$ be
the maximum size of a core. Isolated vertices do not affect $c$.

\begin{theorem}[Forest spectrum]\label{thm:forest}
If $G$ is a finite forest with an edge, then
\[
 \sigma(G)=2-\frac1c,\qquad
 \boxed{\displaystyle\spec(G)=\{t^c:t\in\Z,\ t\ge2\}.}
\]
In every attaining scheme the secret is uniform. If $|\supp S|=t^c$,
every vertex belonging to a maximum core has a uniform share on
$t^{2c-1}$ symbols. Conversely one can attain the optimum with no
share using more than $t^{2c-1}$ symbols.
\end{theorem}

For example, a star has $c=1$. On a path with at least four vertices,
an internal adjacent pair is a core but a connected triple has a
middle vertex with no outside neighbor. Thus $c=2$, and a secret
with six values cannot attain the optimum even if its law is chosen
freely. In terms of independent fair bits, precisely the even block
lengths attain the optimum on this path. Corollary~\ref{cor:blocks}
gives the corresponding rule for any finite source and forest.
All exponents occur: appending a leaf at each vertex of a
$k$-vertex tree gives $c=k$. The original vertices form a core and
no connected core of size at least two can contain a leaf.

\subsection{Equality and divisibility}
Two different equalities enter the argument. The core inequality
bounds a \emph{sum} of $k$ entropies by $(2k-1)H(S)$ from below.
At equality we prove a uniform conditional law for every subset of
the core, and use the two sides of each edge to deduce uniform
marginals (Theorem~\ref{thm:core}). They need not have equal sizes.
For a tree with a new leaf at each vertex, Theorem~\ref{thm:cuts}
describes exactly how the possible sizes split over the edges. There
are $\tau(q)^{k-1}$ labeled vectors for a secret of size $q$, where
$\tau$ counts positive divisors. Only when the \emph{maximum} share
entropy attains the lower bound on a maximum core are its individual
entropies forced to agree. Section~\ref{sec:forests} proves
Theorem~\ref{thm:forest}.

There is also a quantitative obstruction. Put $\sigma_q(G)=\inf\rho$
at fixed secret size $q$. With no restriction on the share alphabets
we prove in Theorem~\ref{thm:gap} that
\[
 q\notin\spec(G)\quad\Longrightarrow\quad
 \sigma_q(G)\ge 2-\frac1c+\frac{1}{72c^3(q+1)q^{1/c}\ln q}.
\]
The key is to condition on witnesses outside an edge, then count
how many symbols on the other end are possible for each secret.
Section~\ref{sec:stability} also gives a sharp order of stability at
each fixed allowed $q$: with excess at most $\varepsilon$, every
maximum-core marginal is within $O_{c,q}(\varepsilon/\ln(1/\varepsilon))$
in total variation of a uniform law on a suitable subset of its support.

\subsection{Relation to earlier results}
Liu and Bi~\cite[abstract]{LB} report a characterization of trees
of information rate $2/3$ and the exclusion of rates strictly between
$3/5$ and $2/3$. In our notation the optimal information rate is
$1/\sigma(G)$.
Csirmaz and Tardos~\cite[Definition~1.1, Lemma~2.1 and Theorem~1.3]{CT}
introduced the core condition used here, proved the sum bound for
general graph cores, and obtained the optimal entropy ratio on trees
with a linear realization of secret dimension $c$. Their star packing
and recurrence underlie the construction in Section~\ref{sec:forests}.
The ratio formula is theirs. For the four-vertex path, Capocelli
et al.~\cite[Corollaries~4.1--4.2 and Remark~2]{CDGV} already gave
the middle-share bounds and constructions for every square.\footnote{The
separate biased binary example at the end of Remark~2 in~\cite[p.~164]{CDGV}
does not give equality under perfect privacy. With $0<p<1/2$, its displayed
law has $\Pr(A=0\mid S=0)=1/2$ and
$\Pr(A=0\mid S=1)=p/(2(1-p))$, so even $A$ alone is not private.
The square construction earlier in that remark is unaffected.}
Related lower bounds use matched independent sets~\cite{CL};
at the ideal ratio the uniformity of an endpoint share also follows
from the atom bound for a private recovering pair~\cite[Theorem~1]{HCGU}.

For a one-bit secret on a four-vertex path, Yamamoto~\cite[Lemma~2,
p.~7]{Yamamoto} proves that if each middle share takes at most three
values, each endpoint share can be mapped to a color so that, given
either secret value, the color pair is uniform on the six ordered pairs of
distinct colors. Here we study equality and near equality in the
entropy ratio for arbitrary finite secret supports, with no bound on
the share alphabets.

The distinction between entropies and cardinalities matters here.
In the log-cardinality convention used, for example, in~\cite{BDSV},
a largest share support $M$ satisfying
$\log M/\log q=(2c-1)/c$ automatically gives $M^c=q^{2c-1}$.
Fixed secret sizes have also been studied for local bounds
in~\cite[Section~4]{FRR}. In the entropy formulation, replacing
$H(X)$ by $\log|\supp X|$ is unwarranted until uniformity has
been proved. Our converse works at sum equality before the individual
entropies are fixed. It does not assume a common alphabet, an underlying
field or independence of all pairs of core shares.

\section{Equality on a connected core}\label{sec:core}

Let $T$ be a tree on a nonempty set $C$ of $k$ vertices. For each
$v\in C$ let $X_v$ be a core variable and $Y_v$ a witness variable.
Write $X_A=(X_v)_{v\in A}$ and similarly for $Y_A$, with the empty
tuple constant. We abbreviate $A\setminus\{v\}$ to $A-v$. A tuple is
\emph{private} if it is independent of $S$ and \emph{recovers} if it
determines $S$. We use only the following conditions:
\begin{equation}\label{eq:core-hyp}
\begin{aligned}
 &Y_C\ \text{and}\ (X_v,Y_{C-v})\ \text{are private} &&(v\in C),\\
 &(X_v,Y_v)\ \text{recovers} &&(v\in C),\\
 &(X_u,X_v)\ \text{recovers} &&(uv\in E(T)).
\end{aligned}
\end{equation}
For example, take a connected vertex set in a graph and choose distinct,
pairwise nonadjacent witnesses outside it, each adjacent to its own
vertex and to no other vertex of the set. One may use any spanning tree
of the set in~\eqref{eq:core-hyp}. There is no restriction on additional
edges within $C$.

The connected-set bound of Csirmaz and Tardos~\cite{CT} concerns the
sum of the core entropies. We keep the sum as the objective in the
equality analysis: the individual entropies need not be equal.

\begin{theorem}[Equality in the core bound]\label{thm:core}
Assume~\eqref{eq:core-hyp} for finite random variables, with
$d=H(S)>0$ and $q=|\supp S|$. Then
\begin{equation}\label{eq:core-bound}
 \sum_{v\in C}H(X_v)\ \ge\ (2k-1)d .
\end{equation}
At equality, $S$ and every $X_v$ are uniform on their respective supports.
Moreover, for every $D\subseteq C$ and every supported value of
$(S,Y_{C\setminus D})$, the conditional law of $X_D$ is uniform on
exactly $q^{|D|}$ points.

In particular, if $H(X_v)\le (2-1/k)d$ for every $v\in C$, there is
an integer $t\ge2$ such that
\[
 q=t^k,\qquad m_v:=|\supp X_v|=t^{2k-1}\quad(v\in C).
\]
\end{theorem}

\begin{proof}
\emph{Two chain rules.}
If $(U,W)$ and $(V,W)$ are private and $(U,V,W)$ recovers, expanding
$I(U;V,S\mid W)$ in two orders gives
\begin{equation}\label{eq:core-shift}
 I(U;V\mid S,W)=I(U;V\mid W)+d .
\end{equation}
Root $T$ at $o$ and order its vertices with parents before children.
For $v\ne o$ write $p(v)$ for its parent and $P_v$ for the earlier
vertices other than $p(v)$. Apply~\eqref{eq:core-shift} on the tree
edges with $W$ constant. Since each $X_v$ is private, the chain rule gives
\begin{equation}\label{eq:core-tree}
\begin{aligned}
 H(X_C\mid S)
 &=\sum_{v\in C}H(X_v)-(k-1)d-\sum_{uv\in E(T)}I(X_u;X_v)\\
 &\quad-\sum_{v\ne o}I(X_v;X_{P_v}\mid S,X_{p(v)}).
\end{aligned}
\end{equation}
Independently order the witnesses, and let $F_v$ consist of the indices
before $v$ in this order. Expand $I(X_C;Y_C\mid S)$ one witness at a time.
In its $v$th term first take $X_v$, then the other core variables.
Using~\eqref{eq:core-shift} with $(U,V,W)=(X_v,Y_v,Y_{F_v})$ gives
\begin{equation}\label{eq:core-witness}
\begin{aligned}
 H(X_C\mid S)
 &=H(X_C\mid S,Y_C)+kd+\sum_{v\in C}I(X_v;Y_v\mid Y_{F_v})\\
 &\quad+\sum_{v\in C}I(Y_v;X_{C-v}\mid S,X_v,Y_{F_v}).
\end{aligned}
\end{equation}
Comparison proves~\eqref{eq:core-bound}. At equality every mutual
information displayed in~\eqref{eq:core-tree} and~\eqref{eq:core-witness}
vanishes, and $H(X_C\mid S,Y_C)=0$. This holds for every root and
every admissible choice of the two orders.

Replace the law of $S$ by the uniform law on its support, keeping the
conditional law of all other variables given $S$ fixed. Recovery persists,
and each private tuple retains its law and is still private. In particular,
the left side of~\eqref{eq:core-bound} does not change. A strict increase
in $d$ would violate the bound. Thus the original secret was uniform.

\emph{Conditional laws.}
Write $p$ for probabilities, with the variable indicated by its lower-case
argument. All conditional probabilities below are evaluated at supported
conditioning values. Fix $D\subseteq C$, let $R=C\setminus D$, and
put the witnesses in $R$ first. For $v\in D$, at any supported joint outcome,
\begin{equation}\label{eq:core-bayes}
\begin{aligned}
 p(y_v\mid s,x_D,y_{F_v})
 &=p(y_v\mid s,x_v,y_{F_v})\\
 &=\frac{p(s\mid x_v,y_v,y_{F_v})}{p(s\mid x_v,y_{F_v})}
      p(y_v\mid x_v,y_{F_v})\\
 &=q\,p(y_v\mid y_{F_v}).
\end{aligned}
\end{equation}
The first line uses the last sum in~\eqref{eq:core-witness}.
The fraction is $q$ by recovery and privacy, and the other mutual
information in~\eqref{eq:core-witness} removes $x_v$ in the last line.
Multiplication over $D$ gives
$p(y_D\mid s,x_D,y_R)=q^{|D|}p(y_D\mid y_R)$.
Since $Y_C$ is private and $(S,Y_C)$ determines $X_D$, Bayes' formula yields
\begin{equation}\label{eq:core-fibers}
 p(x_D\mid s,y_R)
 =\frac{p(x_D\mid s,y_C)\,p(y_D\mid s,y_R)}
        {p(y_D\mid s,x_D,y_R)}=q^{-|D|}.
\end{equation}
Every supported $(s,x_D,y_R)$ has an extension to a supported joint
outcome. This proves the assertion about conditional supports. In
particular $p(x_C\mid s)=q^{-k}$ on support.

\emph{Separation.}
Two consequences of the vanishing terms will let us remove the
conditioning in~\eqref{eq:core-fibers}. First, for every $B\subseteq C$,
\begin{equation}\label{eq:core-markov}
 Y_B\indep X_{C\setminus B}\mid S,X_B .
\end{equation}
Indeed, put the witnesses in $B$ first. For $v\in B$, split
$X_{C-v}$ in the last sum of~\eqref{eq:core-witness} into $X_{B-v}$
followed by $X_{C\setminus B}$. The second term of this chain rule is
$I(Y_v;X_{C\setminus B}\mid S,X_B,Y_{F_v})=0$. Sum over $v\in B$.

Second, conditionally on $S$ the core law factors along $T$ from any
root, by~\eqref{eq:core-tree}:
\begin{equation}\label{eq:core-factor}
 p(x_C\mid s)=p(x_o)\prod_{v\ne o}p(x_v\mid s,x_{p(v)}).
\end{equation}
In particular, the components of $T-u$ are conditionally independent
given $(S,X_u)$, by taking $o=u$. Suppose $A,B\subseteq C-u$ lie in
disjoint collections of these components. Then
\begin{equation}\label{eq:core-separate}
 X_A\indep Y_B\mid S,X_u .
\end{equation}
In fact, in the chain rule for $I(X_A;X_B,Y_B\mid S,X_u)$, the first
term vanishes by the tree factorization. The second vanishes
by~\eqref{eq:core-markov}, splitting off $X_u$ before $X_A$ on its
right-hand side. Thus the joint mutual information vanishes.

\emph{Uniform core marginals.}
For $k=1$ this follows from~\eqref{eq:core-fibers} and the privacy of
$X_C$. Otherwise delete an edge $uv$ and denote the resulting components
by $A\ni u$ and $B\ni v$. Let $n_A(x_u,s)$ count the possible values
of $X_{A-u}$ given $(x_u,s)$, counting the empty tuple once.
By~\eqref{eq:core-separate} this conditional law does not change upon
observing $Y_B$. By~\eqref{eq:core-fibers} with $D=A$ it is uniform:
fixing $x_u$ restricts a uniform law to a fiber. For any supported
$(x_u,y_B)$ the privacy of $(X_u,Y_B)$ gives, for \emph{every} $s\in\supp S$,
\[
 p(x_u\mid y_B)=p(x_u\mid s,y_B)=q^{-|A|}n_A(x_u,s).
\]
Consequently $n_A(x_u,s)$ depends only on $x_u$; write it as $n_A(x_u)$.
Likewise define $n_B(x_v)$.

Write $p_v$ for the marginal law of $X_v$. The endpoints of $uv$ are
independent by~\eqref{eq:core-tree}, and together they recover $S$.
Thus $p(x_u,x_v\mid s)=q\,p_u(x_u)p_v(x_v)$ on support. Factoring
the two sides of the edge in~\eqref{eq:core-factor} now gives
\begin{equation}\label{eq:core-cut-product}
 q^{-k}=p(x_C\mid s)
 =q\,\frac{p_u(x_u)}{n_A(x_u)}\,\frac{p_v(x_v)}{n_B(x_v)} .
\end{equation}
Unconditional independence ensures that \emph{every} pair of marginal
symbols $x_u,x_v$ extends to an outcome for some $s$. Neither factor
on the right depends on $s$. Hence each is constant on its marginal
support. In particular, on every supported branch outcome,
\[
 p(x_B\mid s,x_u)
 =p(x_v\mid s,x_u)\,p(x_{B-v}\mid s,x_v)
 =q\,p_v(x_v)/n_B(x_v)
\]
is a constant depending only on the oriented edge. This applies in
both directions on every edge. Root at an arbitrary $w$ and multiply
these branch masses over the neighbors of $w$. By~\eqref{eq:core-factor},
$q^{-k}$ is $p_w(x_w)$ times their product. Thus $p_w$ is uniform.

Finally the individual bounds in the theorem force equality in the sum
and in each bound. Uniformity gives $m_v^k=q^{2k-1}$. Since
$\gcd(k,2k-1)=1$, comparison of prime exponents gives the stated powers.
\end{proof}

\subsection{The integer conditions on edge cuts}

For an edge $vu$ of $T$ let $D_{v,u}$ denote the component containing
$u$ after deletion of $vu$. Thus $D_{v,u}$ is the branch seen from $v$
in the direction of $u$. Write $T^+$ for the graph obtained from $T$
by adjoining one new leaf at each vertex, with $Y_v$ the share at the
leaf attached to $v$.

\begin{theorem}[Cut characterization]\label{thm:cuts}
Fix an integer $q\ge2$ and positive integers $(m_v)_{v\in C}$. Define
\[
 r_v=\frac{m_v}{q},\qquad b_D=\frac{q^{|D|}}{\prod_{i\in D}r_i}.
\]
The following are equivalent:
\begin{enumerate}
\item[\textup{(i)}] There are variables satisfying~\eqref{eq:core-hyp} with equality
in~\eqref{eq:core-bound}, $|\supp S|=q$ and $|\supp X_v|=m_v$.
\item[\textup{(ii)}] The numbers $r_v$ are positive integers,
\begin{equation}\label{eq:core-integers}
 \prod_{v\in C}r_v=q^{k-1},\qquad
 b_D\in\N\quad\text{for both sides $D$ of every edge cut of $T$}.
\end{equation}
\item[\textup{(iii)}] A perfect scheme on $T^+$ realizes these supports with equality
in~\eqref{eq:core-bound}. It can be chosen with every $Y_v$ uniform
on $q$ symbols.
\end{enumerate}
For $k=1$ the conditions reduce to $m_v=q$.
\end{theorem}

\begin{proof}
Assume (i). Uniformity in Theorem~\ref{thm:core} turns the entropy
equality into $\prod_v m_v=q^{2k-1}$, giving the product in (ii).
For $k=1$ there is nothing more to prove in this direction. Otherwise
every vertex $i$ has a neighbor $j$. As in~\eqref{eq:core-cut-product},
edge independence and recovery give
\begin{equation}\label{eq:core-edge-mass}
 p(x_i\mid s,x_j)=q\,p_i(x_i)=1/r_i
 \qquad\text{on support}.
\end{equation}
Thus $r_i$ is the size of a conditional support, hence an integer.

Fix $D=D_{v,u}$ and put $R=C\setminus(D\cup\{v\})$. By rooting at
$v$ and multiplying~\eqref{eq:core-edge-mass} along the branch, the
law of $X_D$ given $(S,X_v)$ is uniform on $\prod_{i\in D}r_i$ points.
Its law is unchanged by conditioning further on $Y_R$,
by~\eqref{eq:core-separate}. Apply~\eqref{eq:core-fibers} to
$D\cup\{v\}$. Since $(X_v,Y_R)$ is private, we obtain on support
\[
 p(x_v\mid y_R)=p(x_v\mid s,y_R)
 =\frac{\prod_{i\in D}r_i}{q^{|D|+1}}=\frac1{q b_D}.
\]
It remains to divide this conditional support size by $q$. Order the
witnesses with $R$ first and $v$ next. Equation~\eqref{eq:core-witness}
gives $X_v\indep Y_v\mid Y_R$. Recovery by $(X_v,Y_v)$ and privacy of
$(Y_R,Y_v)$ now imply
\[
 p(x_v\mid s,y_R,y_v)
 =q\,p(x_v\mid y_R,y_v)=q\,p(x_v\mid y_R)=1/b_D
\]
on support. This proves integrality for every oriented edge.

Assume (ii). Since $D_{v,u}$ and $D_{u,v}$ partition $C$, while
the branches from $v$ partition $C-v$, the product condition gives
\begin{equation}\label{eq:core-edge-factors}
 b_{D_{v,u}}b_{D_{u,v}}=q,\qquad
 \prod_{u:\,vu\in E(T)} b_{D_{v,u}}=r_v .
\end{equation}
Write $q=\prod_p p^{e_p}$ and take the additive group
$G=\prod_{p\mid q}(\Z/p\Z)^{e_p}$. For each edge $vu$, partition its
copy of the coordinate index set of $G$ into two parts. Give $v$ a
part whose product of coordinate sizes is $b_{D_{v,u}}$, and give $u$
the complement. The first identity in~\eqref{eq:core-edge-factors}
permits this choice prime by prime, independently on each edge.
Let $\pi_{v,u}$ be projection onto the part given to $v$; an empty
part gives a constant projection.

Choose $S$ and $(M_v)_{v\in C}$ mutually independent and uniform in
$G$. Define
\[
 Y_v=S+M_v,\qquad
 X_v=\bigl(M_v,(\pi_{v,u}(Y_u))_{u:\,vu\in E(T)}\bigr).
\]
A leaf and its neighbor recover $S$ by subtraction. Across $vu$ the
two endpoints recover $\pi_{v,u}(S)$ and $\pi_{u,v}(S)$ by subtracting
the corresponding projections of $M_u$ and $M_v$. The two projections
together give $S$.

For privacy, group the observations of an independent set by the
index $i$ of the variable $M_i$ used. The set can see $M_i$ only at
vertex $i$. It can see functions of $S+M_i$ only at neighbors of $i$,
including its leaf. Thus each observed block consists either of $M_i$
or of a tuple of functions of $S+M_i$, never both. Given $S=s$ these
blocks are independent across $i$, and each block has a law independent
of $s$, even if several projections overlap. This proves privacy for
the entire set.

The entries of a fixed $X_v$ use distinct $M_i$ and hence are
independent and uniform given $S=s$, with a product law independent
of $s$. By~\eqref{eq:core-edge-factors} its support has size $qr_v=m_v$.
Each $Y_v$ is uniform on $G$, and the product condition gives equality
in~\eqref{eq:core-bound}. This proves (iii), which implies (i) by the
edges and independent sets of $T^+$.
\end{proof}

\begin{corollary}\label{cor:cut-count}
For fixed $q$, exactly $\tau(q)^{k-1}$ distinct labeled vectors
$(m_v)_{v\in C}$ occur at sum equality on $T^+$, where $\tau(q)$
denotes the number of positive divisors of $q$.
\end{corollary}
\begin{proof}
On each edge $vu$ choose positive integers $a_{v,u},a_{u,v}$ with
product $q$. There are $\tau(q)$ choices per edge. Set
$r_v=\prod_{u:\,vu\in E(T)}a_{v,u}$. Then $\prod_v r_v=q^{k-1}$.
For $D=D_{v,u}$, each internal edge contributes $q$ to
$\prod_{i\in D}r_i$ and the unique boundary edge contributes $a_{u,v}$.
Hence $\prod_{i\in D}r_i=q^{|D|-1}a_{u,v}$ and $b_D=a_{v,u}$.
Theorem~\ref{thm:cuts} gives existence. The same identity recovers
every edge choice from the vector, and~\eqref{eq:core-edge-factors}
shows that every admissible vector arises this way.
\end{proof}

For example, on a path of three core vertices with $q=6$, the vector
$(r_1,r_2,r_3)=(3,4,3)$ is admissible: the cut factors are $2$ on
the singleton sides and $3$ on the other sides. This gives unequal
core entropies at equality. The permutation $(4,3,3)$ has the same
product but fails the cut at the first vertex, since $6/4$ is not an
integer.

\section{From a core to a whole forest}\label{sec:forests}

\begin{proof}[Proof of Theorem~\ref{thm:forest}]
\emph{Necessity.}
Choose any maximum core $C$ and an outside neighbor $y_v$ of each
$v\in C$. The induced graph on $C$ is a tree. The $y_v$ are distinct,
and no $y_v$ is adjacent to another $y_u$ or to a vertex in $C-v$:
any such incidence would close a cycle through the tree. Taking
$Y_v=X_{y_v}$ gives~\eqref{eq:core-hyp}. Thus
\[
 c\max_v H(X_v)\ \ge\ \sum_{v\in C}H(X_v)\ \ge\ (2c-1)H(S).
\]
At ratio $2-1/c$ both inequalities are tight. The last assertion of
Theorem~\ref{thm:core} gives the necessary powers for $S$ and all
the shares on $C$. Since the choice of $C$ was arbitrary, this
applies throughout the union of the maximum cores.

\emph{Edge multiplicities.}
We give the construction for every integer base, making explicit
the coordinate assignment in a star cover. We use the tree recurrence
of Csirmaz and Tardos~\cite[Section~IV]{CT} and the incoming and
outgoing counts of their packing lemma~\cite[Lemma~3.1]{CT}.
Give isolated vertices constant shares. Root every other component
and let $\ch(v)$ be the children of $v$. In the subtree below $v$,
including $v$, let $s_v$ be the largest size of a core containing
$v$, requiring each member to have at least one outside neighbor
in this subtree.
Set $s_v=0$ if no such core exists. This gives zero at leaves, and
otherwise
\begin{equation}\label{eq:recurrence}
 s_v=1+\sum_{u\in\ch(v)}s_u-\min_{u\in\ch(v)}s_u .
\end{equation}
Indeed at least one child must be left out to witness $v$; on any
included branch the parent of the child is in the set, so an
outside neighbor must come from within the branch. Omit a child of
minimum value and take maximizing cores in all positive remaining
branches. For a nonroot one can instead leave the parent outside
and use every positive branch. Hence
\begin{equation}\label{eq:parent}
 1+\sum_{u\in\ch(v)}s_u\le c\qquad(v\text{ not a root}).
\end{equation}
We use the \emph{same} $c$ even in components with smaller cores.

For an edge from parent $p$ to child $v$, prescribe incoming
multiplicities $d_{p,v}=s_v$ at $p$ and $d_{v,p}=c-s_v$ at $v$.
These are nonnegative and add to $c$. At every nonisolated vertex,
\begin{equation}\label{eq:load}
 \sum_{u\sim v}d_{v,u}-\min_{u\sim v}d_{v,u}\le c-1 .
\end{equation}
To see this, omit any one term. Omitting the parent term
gives~\eqref{eq:parent}. Omitting a child term gives a sum of the
other children's values at most $s_v-1$ by~\eqref{eq:recurrence}.
Add $c-s_v$ at a nonroot; at a root use $s_v\le c$.

\emph{Assigning the coordinates.}
Take $S$ uniform in $(\Z/t\Z)^c$, $t\ge2$. Fix a bipartition of each
component into black and white vertices. For each edge, the black
vertex receives a prefix of the $c$ coordinates of its prescribed
length, and the white vertex receives the complementary suffix.
A vertex sends exactly those coordinates its neighbor receives.
At any one vertex all outgoing sets are nested, because its color
is fixed for the whole tree. Their union has size
$c-\min_{u\sim v}d_{v,u}$.

For every pair $(v,j)$ for which $v$ sends coordinate $j$, choose
a fresh uniform symbol $R_{v,j}$ in $\Z/t\Z$, all independent of one
another and of $S$. Put $R_{v,j}$ in $v$'s share and the \emph{same}
symbol $S_j-R_{v,j}$ in the share of every intended recipient.
Each edge recovers every coordinate by addition. An independent
set sees, for each mask, either that mask or copies of its translate,
never both. Conditional on any secret, the blocks belonging to distinct
masks are independent, and the law of each block is independent of
the secret. This proves privacy, including for independent sets
meeting several components. At a nonisolated vertex the number of
symbols stored is
\[
  c-\min_{u\sim v}d_{v,u}+\sum_{u\sim v}d_{v,u}\le 2c-1
\]
by~\eqref{eq:load}. The ratio is at most $(2c-1)/c$, so the lower
bound is attained. This proves both sufficiency and the stated
support ceiling.
\end{proof}

\begin{corollary}[A common capacity]\label{cor:capacity}
For fixed integers $q\ge2$ and $M\ge1$, the optimal forest ratio
is attained with secret support $q$ and every share supported on at
most $M$ symbols if and only if $q=t^c$ and $M\ge t^{2c-1}$ for an
integer $t\ge2$.
\end{corollary}
\begin{proof}
A maximum core supplies the necessary share size. The coordinate
construction meets that size bound simultaneously at all vertices.
\end{proof}

\begin{corollary}[Independent copies of vertices]\label{cor:twins}
Replace each vertex of the forest by a nonempty finite independent
class, joining two classes completely when their original vertices
are adjacent and adding no other edges. The new graph has the same
optimal ratio and support spectrum, with the same criterion in
Corollary~\ref{cor:capacity}.
\end{corollary}
\begin{proof}
Restrict to one representative of each class in one direction.
In the other, give all members of a class the original share.
An independent set projects to an independent set, and repetition
does not change the information in a tuple. Both operations preserve
the secret and cannot increase the largest share entropy or support.
\end{proof}

\section{Stability on a core}\label{sec:stability}

Throughout the remainder of the paper $\log$ means $\ln$, and entropies
are in nats. The ratio does not depend on this choice. Write $U_A$ for
the uniform law on a nonempty finite set $A$ and use total variation
$\|p-p'\|_{\rm TV}=\tfrac12\sum_x|p_x-p'_x|$.

Keep the hypotheses~\eqref{eq:core-hyp}. Put
\[
 d=\log q,\qquad \alpha=2-1/k,\qquad M=q^\alpha .
\]
Suppose $h_v=H(X_v)\le(\alpha+\varepsilon)H(S)$ for all $v\in C$
and put $\tau=k\varepsilon d$. As before, reweight $S$ to be uniform
on its support. Write $P_S^0$ for its old law. All probabilities and
expectations below refer to the new law. The individual share laws
are unchanged. The following exact accounting identity gives the
first stability estimate:
\begin{align}
 e&=\sum_{v\in C}h_v-(2k-1)d\ge0,\nonumber\\
 e+k(\alpha+\varepsilon)D(P_S^0\Vert U_{\supp S})
   &+\sum_{v\in C}\bigl((\alpha+\varepsilon)H(P_S^0)-h_v\bigr)=\tau .
 \label{eq:prior-account}
\end{align}
Indeed the divergence equals $d-H(P_S^0)$. Thus
\begin{equation}\label{eq:prior}
 D(P_S^0\Vert U_{\supp S})\le\frac{\varepsilon d}{\alpha+\varepsilon},
 \qquad e-(k-1)\varepsilon d\le h_v-\alpha d\le\varepsilon d .
\end{equation}

\begin{lemma}[Contraction]\label{lem:contract}
Let $K$ be a nonempty connected subtree of $T$. For each $u\in K$
let $R_u$ be the vertices outside $K$ whose path to $K$ first meets
$K$ at $u$, and put $W_u=Y_{R_u}$, $W=Y_{C\setminus K}$. Then
\[
 0\le \sum_{u\in K}H(X_u\mid W_u)-(2|K|-1)d\le e .
\]
\end{lemma}
\begin{proof}
Given any supported $W$, the variables on $K$ satisfy
\eqref{eq:core-hyp} with uniform secret. Apply the core bound and
average. Replacing $W$ by $W_u$ in its $u$th term only increases the
sum. For the other direction put $B_u=R_u\cup\{u\}$. The tree
expansion~\eqref{eq:core-tree} on $B_u$ gives
\[
 H(X_{B_u}\mid S)\le\sum_{x\in B_u}h_x-|R_u|d.
\]
Expanding one witness at a time as in~\eqref{eq:core-witness} gives
$I(X_{B_u};W_u\mid S)\ge |R_u|d$. The entropy left over is at least
$H(X_u\mid S,W_u)=H(X_u\mid W_u)$ by privacy. Sum over the partition
$(B_u)_{u\in K}$.
\end{proof}

We use a conditional version of the standard atom bound for private
recovering pairs~\cite[Theorem~1]{HCGU}; see also
Uduwerelle~\cite[p.~8, (1.6)]{Uduwerelle}. Yamamoto~\cite[Lemma~1,
p.~6]{Yamamoto} identifies the binary case as a special case of
Blundo, De Santis and Giorgio Gaggia~\cite[Lemma~3.2]{BDG}.
If $(A,Z)$ and $(B,Z)$ are private and
$(A,B,Z)$ recovers, then $p(a\mid z)\le1/q$. In fact, for fixed
$a,z$ the sets of $B$-values decoding to different secrets are disjoint.
Under the common law of $B$ given $z$ each has probability at least
$p(a\mid z)$, by conditioning on the corresponding secret and using
privacy of $(A,Z)$. This proves the bound. The bound alone does not
give the uniformity in Theorem~\ref{thm:core}: on the four-vertex path
with four possible secrets, each optimal middle share has eight
equiprobable values, of mass $1/8$ rather than $1/4$.

\subsection{Simultaneous marginal estimates}

A small entropy excess does not bound the actual number of symbols.
Append independent noise with mass $1-p$ at one symbol and mass $p/N$
at each of $N$ others. Its entropy is $H_{\rm bin}(p)+p\log N$,
which can tend to zero as $N\to\infty$, while the enlarged marginal
has distance at least $1-p-1/(N+1)$ from uniform on its full support.
We therefore select a subset of symbols.

\begin{theorem}\label{thm:stability}
For $v\in C$ let $m$ be its degree in $T$ and set
\[
 K_m=\left(2\sqrt{2(5m+3)}+m^2d/\sqrt2\right)^2,\qquad
 \nu_v=(K_m+1)\tau .
\]
Let $A_v=\{x:p_v(x)\ge1/(\exp(1)M)\}$, where $p_v$ is the law of $X_v$.
Then simultaneously for all $v$
\begin{align}
 \Pr(X_v\notin A_v)&\le2\nu_v,\qquad
 \left||A_v|/M-1\right|\le\tau+4\nu_v,\label{eq:trim}\\
 \|p_v-U_{A_v}\|_{\rm TV}
 &\le\tfrac12(\sqrt{6\nu_v}+\tau+4\nu_v)
 \quad\text{if } A_v\ne\varnothing .\label{eq:tv}
\end{align}
In particular $2\nu_v<1$ guarantees nonemptiness.
\end{theorem}

\begin{proof}
For a random variable $Z$ put $\psi(t)=t^2/(1+|t|)$ and
$N(Z)=(\mathbb E\psi(Z))^{1/2}$. The even function $\psi$ is convex
and $1$-Lipschitz. Thus $N$ contracts under conditional expectation by Jensen,
and it satisfies the triangle inequality: the function
$t/\sqrt{1+t}$ on $t\ge0$ is increasing and subadditive, so apply the
$L^2$ triangle inequality. Also $\psi(t)\le2(t+\exp(-t)-1)$, by
integrating $1-\exp(-s)\ge s/(1+s)$ for $t\ge0$ and by the exponential
series for $t<0$.

Write $\ell(A\mid B)=-\log p(A\mid B)$ on a draw, and
$\imath(A;B\mid Z)=\ell(A\mid Z)-\ell(A\mid B,Z)$.
For any log likelihood ratio $j=\log(p/p')$ under $p$,
$\mathbb E\exp(-j)\le1$, so $N(j)^2\le2\mathbb E j$. This applies to
each information density, by comparison with the conditionally
independent law. In particular, for a sum $R$ of at most $n\ge1$
such densities and a nonnegative variable $U$,
\begin{equation}\label{eq:cost}
 \mathbb E\psi(R+U)\le 2n\,\mathbb E(R+U).
\end{equation}
Use the triangle inequality and Cauchy--Schwarz for $R$, then the
Lipschitz bound for adding $U$.

Take $K=\{v\}\cup N_T(v)$ in Lemma~\ref{lem:contract}; $W_v$ is
empty. Write $a=\ell(X_v)-d$ and $b_u=\ell(X_u\mid W_u)-d$ for
$u\sim v$. These variables are nonnegative by the atom bound.
Put $R_v=a+\sum_{u\sim v}b_u-md$ and $\theta=\mathbb E R_v\le e$.
We claim
\[
 \mathbb E\psi(R_v)\le2(5m+3)\theta,\qquad
 I(X_v;X_u,W_u)\le\theta\quad(u\sim v).
\]
First change each conditioning tuple $W_x$ to $W$, recording
$\imath(X_x;W\mid W_x)$, $x\in K$. Next expand the core sum on $K$
given $W$ by the two chain rules~\eqref{eq:core-tree}
and~\eqref{eq:core-witness}, rooted at $v$. These are pointwise
identities with every error retained: replace each conditional entropy
by $\ell$ and each mutual information by $\imath$. The chain rule
holds for conditional probabilities, and the shift in
\eqref{eq:core-shift} is exactly $d$ on every supported outcome by
uniformity, privacy and recovery. Thus we have at most $m+1$ initial
densities, $m$ edge and at most $m$ other tree densities, $2(m+1)$
witness densities and the nonnegative $\ell(X_K\mid S,Y_K,W)$.
Apply~\eqref{eq:cost}. Moreover $I(X_v;W)$ and
$I(X_v;X_u\mid W)$ both occur among their expectations, and their
sum dominates $I(X_v;X_u,W_u)$.

Replace $b_u$ by $\widehat b_u=\min(b_u,md)$ to form $\widehat R_v$.
If anything changes, $0\le\widehat R_v\le R_v$; otherwise equality
holds. By Pinsker's inequality applied to $(X_u,W_u)$ given $X_v$
and then averaging the squared bound,
\[
 \big\|\mathbb E(\widehat b_u\mid X_v)-\mathbb E\widehat b_u\big\|_2
 \le md\sqrt{\theta/2}.
\]
Take the conditional expectation of $\widehat R_v$ given $X_v$,
subtract its mean and then subtract the $m$ centered branch terms.
Since $N(Z)\le\|Z\|_2$ we get
$N(\ell(X_v)-h_v)\le\sqrt{K_m e}$. A shift by
$h_v-\log M$ costs at most $\tau$ for the expectation of $\psi$ by
\eqref{eq:prior}. Thus for $Z=\ell(X_v)-\log M$,
$\mathbb E\psi(Z)\le\nu_v$.

Finally put $f(t)=\mathbf1_{\{t\le1\}}\exp t$. One has
$|f(t)-1-t|\le4\psi(t)$ and $(f(t)-1)^2\le6\psi(t)$.
On $[-1,1]$ use Taylor's theorem and
$|\exp t-1|\le(\exp(1)-1)|t|$; outside it use
$\psi(t)\ge |t|/2$ and $|f(t)-1|\le1$.
Now $\mathbb E f(Z)=|A_v|/M$ and $\Pr(Z>1)\le2\nu_v$.
This proves~\eqref{eq:trim}. The $\ell^1$ distance from $p_v$ to
$\mathbf1_{A_v}/M$ is $\mathbb E|f(Z)-1|\le\sqrt{6\nu_v}$.
Renormalization costs at most $\tau+4\nu_v$ more.
\end{proof}

\subsection{The sharp marginal rate at fixed allowed size}

\begin{theorem}\label{thm:sharp-rate}
Fix $k,q$ with $q=t^k$ for an integer $t\ge2$, and let $\varepsilon$ tend to zero.
Uniformly over the laws above and over $v\in C$,
\[
 \min_{\varnothing\ne A\subseteq\supp X_v}\|p_v-U_A\|_{\rm TV}
 =O_{k,q}\!\left(\frac{\varepsilon}{\log(1/\varepsilon)}\right).
\]
One may use $|A|=M$. This order cannot be improved, even for a given
forest and a chosen vertex of a maximum core.
\end{theorem}
\begin{proof}
For sufficiently small $\varepsilon$, \eqref{eq:trim} gives
$|A_v|=M$ by integrality. Put $\beta_v=\Pr(X_v\notin A_v)$,
$\beta=\max_v\beta_v$, $E=\bigcap_v\{X_v\in A_v\}$ and $p=\Pr(E^c)$.
Then $\beta\le p\le k\beta=O_{k,q}(\varepsilon)$. We first claim
\begin{equation}\label{eq:linear-trim}
 \max_v\|p_v-U_{A_v}\|_{\rm TV}=O_{k,q}(p).
\end{equation}

Replace each $Y_v$ by its decoder table on $A_v$, filling impossible
entries arbitrarily. There are at most $q^M$ tables. Privacy persists
before conditioning. The law $\pi$ given $E$ of the secret, core
tuple and tables has at most $qM^kq^{kM}$ atoms, and recovery holds
on its support. It need not be private. For a probability vector $r$
on these atoms, take the vector of residuals
\[
 F_{s,z}(r)=q\,r(S=s,Z=z)-r(Z=z)
\]
for every secret and value of each of the $k+1$ required private views
$Z$ with the new tables. Removing mass $p$ from the original law gives
$(1-p)\|F(\pi)\|_1\le 2q(k+1)p$.

Cut the simplex on these atoms by closed halfspaces choosing the
sign of each residual at $\pi$ (either sign at zero). On this
polytope $\|F\|_1$ is linear. Up to relabeling there are only finitely
many possible supports and sign choices for fixed $k,q$, hence only
finitely many vertices. If any vertex has nonzero residual norm,
the least such norm is positive and depends only on $k,q$.
In a vertex decomposition of $\pi$, the total weight of such vertices
is therefore $O_{k,q}(p)$. At a zero-residual vertex the secret is
uniform by summing over $z$, the required privacy holds and recovery
persists. Each core entropy is at most $\log M$. Since
$k\log M=(2k-1)d$, the core inequality forces every marginal to be
uniform on $A_v$. Mixing and restoring the removed mass proves
\eqref{eq:linear-trim}.

The marginal conditioned on $A_v$ is also within $O_{k,q}(\beta)$
of uniform. Its divergence from uniform is $O_{k,q}(\beta^2)$, by
$\log x\le x-1$ applied to the likelihood ratio, which bounds
divergence by $M$ times the sum of squared probability differences.
For a vertex attaining $\beta>0$, split the entropy according to
membership in $A_v$. With the binary entropy in nats this gives
\[
 \varepsilon d\ge h_v-\log M
 \ge H_{\rm bin}(\beta)-\beta\log M-O_{k,q}(\beta^2)
 \ge \beta\log(1/(M\beta))-O_{k,q}(\beta^2).
\]
Since $\beta=O_{k,q}(\varepsilon)$, this and~\eqref{eq:linear-trim}
give the stated rate. If $\beta=0$ the conclusion already follows.

For sharpness, start with an attaining scheme and split one symbol
of the chosen share of mass $1/M$ into two symbols of masses
$1/M-a$ and $a$ by independent local randomness. Recovery and privacy
persist. The extra entropy is $H_{\rm bin}(Ma)/M\sim a\log(1/a)$
as $a\downarrow0$. The original $M$ symbols give distance $a$.
Omitting any other symbol loses at least $1/M-a$, and keeping all
symbols gives distance at least $1/(M+1)-a$. Hence for small $a$ the
best distance is $a$. Choosing $a$ to make the extra entropy
$\varepsilon d$ proves sharpness.
\end{proof}

\section{An explicit gap at forbidden sizes}\label{sec:gap}

Let $\sigma_q(G)$ be the infimum of the entropy ratio over perfect
schemes on $G$ with exactly $q$ supported secrets. The next result
uses only a core of size $k$, even in an ambient graph with cycles.
It is independent of the marginal estimates in
Theorems~\ref{thm:stability} and~\ref{thm:sharp-rate}.

\begin{theorem}[Arithmetic gap]\label{thm:gap}
Let $k\ge2$ in~\eqref{eq:core-hyp}. Write
$\rho_C=\max_{v\in C} H(X_v)/H(S)$. For either $x=q^{1/k}$ or
$x=q^{1-1/k}$ put $n=\lfloor x\rfloor$ and
\[
 y(x)=\frac{(x-n)(n+1-x)}{x^2+n(n+1)},\qquad C_0=6+9\log q .
\]
Then
\begin{equation}\label{eq:fractional}
 \rho_C-\left(2-\frac1k\right)
 \ge\frac{y(x)}{k\log q\,(19/2+C_0/x)} .
\end{equation}
In particular, if $G$ is a forest with maximum core size $c$ and
$q$ is not a $c$th power, then
\begin{equation}\label{eq:explicit-gap}
 \boxed{\displaystyle
 \sigma_q(G)\ge 2-\frac1c+
 \frac{1}{72c^3(q+1)q^{1/c}\ln q}.}
\end{equation}
\end{theorem}

\subsection{A conditional path and its row maxima}
Set $\varepsilon=\rho_C-\alpha$, $\tau=k\varepsilon d$ and use the
uniform prior and notation of Section~\ref{sec:stability}. Choose a
leaf $i$ of the core tree and its neighbor $j$, and put
\[
 A=X_i,\quad B=X_j,\quad Z=Y_{C\setminus\{i,j\}},\qquad
 M_A=q^{2-1/k},\quad M_B=q^{1+1/k}.
\]
Lemma~\ref{lem:contract} applied to this edge gives
\begin{equation}\label{eq:path-slack}
 0\le\theta:=H(A)+H(B\mid Z)-3d\le e\le\tau .
\end{equation}
The first entropy is \emph{unconditional} because $i$ is a leaf.
Given any supported $Z=z$, the variables $Y_i,A,B,Y_j$ form a
perfect four-vertex path with uniform secret: the three opposite
pairs $(Y_i,Y_j),(A,Y_j),(B,Y_i)$ are private and each edge recovers.

Let $P_z(a,b)=p(a,b\mid z)$ and $p_{asb}=p(a,b\mid S=s,z)$, suppressing
$z$ in the latter notation. Let $p_z(a),p_z(b)$ be the conditional
marginals. Fix $a$ and complete the decoder $f_a$ on $Y_i$ arbitrarily
outside its support with $a$. Then
\[
 p_{asb}\le \sum_{u:f_a(u)=s}p(u\mid z)\,p(b\mid Y_i=u,z)
 \le \frac{\Pr(f_a(Y_i)=s\mid z)}q.
\]
The first step uses privacy of $(B,Y_i,Z)$; the second is the atom
bound on $B$ with partner $Y_j$ given $(Y_i,Z)$. Thus
\begin{equation}\label{eq:collide}
 \sum_s\max_b p_{asb}\le 1/q,\qquad
 \sum_b P_z(a,b)^2\le p_z(a)/q^3,\qquad
 \sum_{a,b}P_z(a,b)^2\le q^{-3}.
\end{equation}
Indeed each pair $a,b$ is compatible with at most one $s$, while
$\sum_b p_{asb}=p_z(a)$ for every $s$. The transposed bounds also hold.
It is the sum of the row maxima that is controlled; no bound of
$q^{-2}$ on each individual maximum is needed.

\subsection{Two losses and a product comparison}
Take $P=P_{A,B,Z}$ and $Q=P_A P_{B,Z}$, and set
\[
 U=\log(M_Ap_A(A)),\qquad V=\log(M_Bp(B\mid Z)),\qquad T=U+V .
\]
Here $p_A$ is unconditional. Under $Q$, $U$ and $V$ are independent
with their original marginal laws. Both are at most $d$ by the atom
bound. Moreover $-\mathbb E_P T=\theta$ since $M_A M_B=q^3$.
By~\eqref{eq:prior}, $-\varepsilon d\le\mathbb E U\le
(k-1)\varepsilon d-e$. Since $\mathbb E V=-\theta-\mathbb E U$
and $0\le\theta\le e$, we have $|\mathbb E U|,|\mathbb E V|\le\tau$.

For $w_+=\max(w,0)$ define
\[
 \Phi(t)=2(\exp(t/2)-1)-t,\qquad
 F(t)=1-(1+t/2)_+^2\exp(-t).
\]
Both are nonnegative, and
\begin{equation}\label{eq:two-losses}
 \mathbb E_P\Phi(T)\le\theta,\qquad \mathbb E_Q F(T)\le\theta .
\end{equation}
Indeed $Q_z(a,b)=p_A(a)p_z(b)$, so
$\mathbb E_{P_z}\exp(T/2)=q^{3/2}\sum_{a,b}P_z\sqrt{Q_z}\le1$
by Cauchy--Schwarz and~\eqref{eq:collide}. For the second bound sum
\[
 q^3P_z(a,b)^2-(T+2)P_z(a,b)+Q_z(a,b)
\]
over the support of $Q_z$ and average over $z$. The total is at most
$\theta$ by~\eqref{eq:collide}. Since $\exp T=q^3Q_z(a,b)$, minimizing
each quadratic over nonnegative values of $P_z(a,b)$ gives the lower
bound $Q_z(a,b)F(T)$, also for pairs missing from the true law.

Write $\bar u=\max(-1,\min(1,u))$. We claim
$F(t)\ge\min(t^2,4)/9$. For $|t|\le2$ differentiation gives
\[
 F(t)/t^2=\tfrac12\int_0^1 s(1+st/2)\exp(-st)\,ds
\]
with the continuous value at zero. On $[0,2]$ the integrand decreases
with $t$ and $F(2)/4>1/9$. On $[-2,0]$ the factor after $s$ is at
least $1-s^2$: put $r=-st/2\in[0,s]$ and use
$(1-r)(1+2r)\ge1-r^2$. Outside $[-2,2]$ use
monotonicity away from zero. By oddness and contraction of clipping,
$|\bar U+\bar V|\le\min(|T|,2)$, so independence under $Q$ gives
\[
 \operatorname{Var}(\bar U)+\operatorname{Var}(\bar V)\le9\theta .
\]

Put $\mu_U=\mathbb E\bar U$ and similarly for $V$. If $\mu_U\ge0$,
then $\Pr(U<-1)\le\operatorname{Var}(\bar U)$ and
\[
 (-1-U)_+\le d\,\mathbf1_{\{U<-1\}}+(-1-T)_+
 \le d\,\mathbf1_{\{U<-1\}}+2\Phi(T).
\]
The minimum of $2\Phi(t)+1+t$ on $t\le-1$ is $2\log 2-1>0$.
If $\mu_U<0$, use $(U-1)_+\le d\,\mathbf1_{\{U>1\}}$ and the
opposite tail variance bound. Applying both arguments also to $V$
and using~\eqref{eq:two-losses} gives
\begin{equation}\label{eq:clipped}
 |\mu_U|+|\mu_V|\le C_0\tau,\qquad
 J:=\mathbb E(\bar U^2+\bar V^2)\le9\tau+C_0^2\tau^2 .
\end{equation}
The clipped sum has the sign of $T$ or is zero, and differs from $T$
only on an event of probability at most $J$. Under $P$, use
$T_+^2\le4\Phi(T)$ and Cauchy--Schwarz to get
\begin{equation}\label{eq:clipped-sum}
 -\mu_U-\mu_V\le\tau+2\sqrt{\tau J}.
\end{equation}

\subsection{Counting possible neighbors before averaging}
\begin{proof}[Proof of Theorem~\ref{thm:gap}]
First take $x=q^{1/k}$, $n=\lfloor x\rfloor$, $h=n(n+1)$.
Choose subsets $C_z,D_z$ of the two alphabets, and write
\[
 a_0=\mathbb E_Z|C_Z|/M_A,\quad b_0=\mathbb E_Z|D_Z|/M_B,\quad
 p_0=\Pr(A\notin C_Z),\quad p_1=\Pr(B\notin D_Z).
\]
Fix $z,a$ with $p_z(a)>0$. For each secret let $m_s$ count the
$b\in D_z$ with $p_{asb}>0$, and put
$t_s=\sum_{b\in D_z}p_{asb}/p_z(a)$. Then $0\le t_s\le1$,
$\sum_s m_s\le |D_z|$ by recovery, and
\[
 (2n+1)t_s\le m_s+h\max_b p_{asb}/p_z(a).
\]
Indeed for $m_s>0$ multiply $2n+1\le m_s+h/m_s$ by $t_s$, using
$(m_s-n)(m_s-n-1)\ge0$ and $t_s/m_s\le \max_b p_{asb}/p_z(a)$.
The case $m_s=0$ is immediate. Sum over $s$,
multiply by $p_z(a)/q$ and sum over supported $a\in C_z$.
The left side becomes $(2n+1)\Pr(A\in C_z,B\in D_z\mid Z=z)$.
By~\eqref{eq:collide} the right side is at most
$|D_z|/q+h|C_z|/q^2$. Averaging over $Z$ gives
\begin{equation}\label{eq:integer-count}
 (2n+1)(1-p_0-p_1)\le x b_0+(h/x)a_0 .
\end{equation}
Counting zero conditional masses in $C_z$ only enlarges the right side.

Let $R_A=(2n+1)x/h$, $R_B=(2n+1)/x$ and $\lambda=h/(x^2+h)$.
Use $C_z=\{a:U(a)\ge-\log R_A\}$ independent of $z$ and
$D_z=\{b:V(b,z)\ge-\log R_B\}$, taking only positive symbols for
the corresponding likelihoods. For $H_R(u)=\min(\exp(-u),R)$,
\[
 \mathbb E H_{R_A}(U)=a_0+R_Ap_0,\qquad
 \mathbb E H_{R_B}(V)=b_0+R_Bp_1.
\]
Thus~\eqref{eq:integer-count} implies
\begin{equation}\label{eq:h-count}
 1+y(x)=\frac{(2n+1)x}{x^2+h}
 \le\lambda\mathbb E H_{R_A}(U)+(1-\lambda)\mathbb E H_{R_B}(V).
\end{equation}
For $x=q^{1-1/k}$ transpose the count, using the column version of
\eqref{eq:collide}. This gives~\eqref{eq:h-count} with $U,V$
interchanged. The underlying product comparison is unchanged:
we still threshold the unconditional law of $A$ and the conditional
law of $B$ given $Z$.

Since $n\le x<n+1$, both thresholds are at most $3$,
$\lambda,1-\lambda\le2/3$, and
$|\lambda-1/2|\le1/(2x)$ by $|x^2-h|\le x$.
For $R\le3$,
$H_R(u)\le1-\bar u+\bar u^2$ by the exponential series on $[-1,1]$
and the cap outside this interval. Hence
\eqref{eq:clipped}--\eqref{eq:h-count} give
\begin{align*}
 y(x)&\le\tfrac12\tau+\sqrt{\tau J}+\frac{C_0}{2x}\tau+\tfrac23 J\\
 &\le P_x\tau+Q_0\tau^2,\qquad
 P_x=\tfrac{19}2+\frac{C_0}{2x},\qquad Q_0=\tfrac56 C_0^2 ,
\end{align*}
where $\sqrt{\tau J}\le3\tau/2+J/6$. Therefore
\[
 \tau\ge\frac{2y(x)}{P_x+\sqrt{P_x^2+4Q_0y(x)}}
 \ge\frac{y(x)}{19/2+C_0/x}.
\]
The last step uses $\sqrt{Q_0y(x)}\le C_0/(2x)$. This proves
\eqref{eq:fractional}.

For forbidden $q$ take $x=q^{1/k}$. Then $n^k\le q-1$ and
$(n+1)^k\ge q+1$. Integrating the derivative of $s^{1/k}$ on
$[q-1,q]$ and $[q,q+1]$ gives
$\min(x-n,n+1-x)\ge x/[k(q+1)]$.
Since the larger distance is at least $1/2$ and
$h\le x^2+x$, we have $y(x)\ge1/[6k(q+1)x]$. Finally
\[
 19/2+C_0/x\le31/2+9k/\exp(1)\le12k\qquad(k\ge2).
\]
Apply this to any maximum forest core and take the infimum to
obtain~\eqref{eq:explicit-gap}.
\end{proof}

For example, on a four-vertex path at $q=6$ the elementary
bound~\eqref{eq:explicit-gap} gives a ratio above $1.500056$;
the fractional bound~\eqref{eq:fractional} gives more than $1.50031$.
Neither bound is proposed as the exact fixed-size infimum. No
positive lower bound independent of $q$ is possible for $c>1$:
restrict the uniform optimum on $t^c$ symbols to $t^c-1$ equally
likely secrets. The share marginals do not change, so
\[
 2-1/c<\sigma_{t^c-1}(G)\le
 \frac{(2c-1)\log t}{\log(t^c-1)}\longrightarrow 2-1/c.
\]

\subsection{Exact and approximate optimality for blocks}

Suppose the secret consists of \(n\) independent draws from a law \(P\)
with support size \(r\ge 2\). The entire block is shared as one secret:
there is no restriction on how different coordinates are encoded together.
For any prescribed secret law \(Q\), write \(\sigma(G;Q)\) for the
infimum of the entropy ratio with that law.

\begin{corollary}[Optimal block lengths]\label{cor:blocks}
Let \(G\) be a finite forest with an edge and maximum core size \(c\).
For \(P\) as above, put
\[
 \alpha=2-1/c,\qquad \lambda_P=\frac{\log r}{H(P)},\qquad
 L=\frac{c}{\gcd(c,g)},\qquad g=\gcd\{v_p(r):p\text{ prime},\ p\mid r\},
\]
where \(v_p(r)\) is the exponent of \(p\) in \(r\).
For every positive integer \(n\),
\[
 0\le \sigma(G;P^{\otimes n})-\lambda_P\alpha
 \le \frac{\lambda_P(2c-1)}{n\log r}\,r^{-n/c}.
\]
The left inequality is an equality exactly when \(L\mid n\), and
then a finite scheme realizes the infimum. If \(L\nmid n\), the excess
is at least \(\lambda_P/[72c^3(r^n+1)r^{n/c}n\log r]\).
Thus \(L\) is the least positive block length at which a finite scheme
attains \(\lambda_P\alpha\). In particular, independent fair bits attain
the optimal forest ratio precisely at block lengths divisible by \(c\).
For every \(P\) as above,
\[
 \lim_{n\to\infty}\sigma(G;P^{\otimes n})=\lambda_P\alpha,
\]
which is strictly larger than \(\alpha\) if \(P\) is nonuniform.
\end{corollary}

\begin{proof}
For any law \(Q\) of support size \(q\ge2\), the reweighting argument
of Section~\ref{sec:core} works in both directions between \(Q\) and
the uniform law on the same support. The conditional laws of the shares
given the secret are unchanged. Recovery is preserved, and every
independent-set view keeps its law because that law is the same at each
secret value. Thus the possible values of \(\max_v H(X_v)\) are the
same for all these priors. Since \(H(Q)\le\log q\), the uniform prior
minimizes the ratio for each such conditional law. Taking infima gives
\[
 \sigma(G;Q)=\frac{\log q}{H(Q)}\,\sigma_q(G).
\]
Apply this with \(Q=P^{\otimes n}\), so \(q=r^n\) and \(H(Q)=nH(P)\).
By Theorems~\ref{thm:forest} and~\ref{thm:gap},
\(\sigma_q(G)=\alpha\) exactly when \(q\) is a \(c\)th power, with
attainment in that case. Reweighting preserves attainment for the
prescribed law. The power condition is \(c\mid n v_p(r)\) for every
prime \(p\mid r\), equivalently \(c\mid ng\), or \(L\mid n\).
In the other cases the stated lower bound is Theorem~\ref{thm:gap}
at \(q=r^n\), scaled by \(\lambda_P\).

Finally, set \(x=q^{1/c}\), \(t=\lceil x\rceil\). Restrict an optimal
scheme for \(t^c\) secrets to any \(q\) of them, uniformly. The same
privacy argument preserves all share marginals. Hence
\[
 0\le \sigma_q(G)-\alpha
 \le \frac{(2c-1)\log(t/x)}{\log q}
 \le \frac{2c-1}{q^{1/c}\log q},
\]
using \(\log(t/x)\le (t-x)/x\le 1/x\).
Multiplication by \(\lambda_P\) gives the upper bound. Its right-hand
side tends to zero, and \(H(P)<\log r\) for a nonuniform source.
\end{proof}

\section{Formal verification and finite checks}\label{sec:verification}

\subsection{Formal verification}
The accompanying Lean~4 development~\cite{demoura2021,mathlib2020}
proves all eleven numbered results in Sections~1--5. It uses finite
sample spaces with positive atom masses, obtained by retaining just
the supported outcomes. Observations may have unused symbols. The
formalization proves the equivalence of the entropy conditions of
Section~1.1 with deterministic recovery on edges and independence of
every independent-set view. It uses natural logarithms throughout;
this changes neither entropy ratios nor the equality conditions.
The fixed-size infimum ranges over arbitrary finite joint laws with
the prescribed secret support, without a bound on share alphabets.

Some proofs differ from the arguments above. At sum equality, the
formal proof obtains uniformity of each core share from the centered
star estimate at zero excess. This estimate uses the core inequality
but not its equality characterization. For Theorem~\ref{thm:sharp-rate},
the formal proof subtracts measures supported entirely on the retained
symbols from the compressed law. A compactness argument on the remaining
finite supports gives the linear estimate~\eqref{eq:linear-trim}.
For the matching lower bound it appends one common independent bit
to the shares. Theorem~\ref{thm:gap} includes both choices of $x$
in~\eqref{eq:fractional} and the constant in~\eqref{eq:explicit-gap}.

For Corollary~\ref{cor:blocks}, the secret law is the product measure
on all length-$n$ words. The formalization optimizes over joint
schemes for the entire word. It proves both equality of the infimum
with the limiting value and existence of a finite scheme at that
value precisely at the stated lengths.

The entry point is \texttt{Forest.lean}. The proof index in the
supplement maps each result to its declarations. The accompanying
audit checks the transitive dependencies of all local theorems,
allowing only propositional extensionality, classical choice and
quotient soundness.

\subsection{Independent examples}
The accompanying program \texttt{check\_forests.py} checks
\eqref{eq:recurrence} and the coordinate loads against direct core
searches on the 986 unlabeled trees with two through twelve vertices,
using all $11{,}005$ root choices. For core trees with two through
five vertices and $q\in\{2,4,6,12\}$ it compares the cut criterion
with independent edge factorizations. Of $124{,}875$ labeled tuples
satisfying the product condition, $5{,}657$ satisfy every cut.
It also enumerates the exact joint laws of seven small examples.
The independent program \texttt{check\_stability.py} tests the
path inequalities on integer counts from $89{,}999$ elementary
outcomes and $9{,}350$ further outcomes with an additional conditioning
variable. It checks the threshold identities with rational arithmetic
and compares the bounds numerically with constructions at $5{,}454$
forbidden parameter pairs.
These computations illustrate the constructions; none is a premise
of the proofs.

\section*{Use of AI tools}
AI tools assisted with literature searches, proof search, mathematical derivations, implementation, formalization and drafting. The author directed the work and is responsible for the mathematical claims. Section~\ref{sec:verification} specifies the scope of the formal proofs and computational checks.

\section*{Data availability}
The accompanying supplement contains the Lean sources, dependency manifest, proof index and audit instructions, together with the two independent programs for the finite checks. Both programs generate their examples and require no external data.

\def\bibliofont{\normalfont\normalsize}
\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}